\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Total Variation and Excedances of Luce Permutations Along a Temperature Path},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\eps}{\varepsilon}

\title[Total variation and excedances along a Luce temperature path]{Total Variation and Excedances of\\ Luce Permutations Along a Temperature Path}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status. The paper's page is at \href{https://learnedresponselabs.github.io/papers/luce_tv_excedances_temperature_path.html}{\mbox{\nolinkurl{https://learnedresponselabs.github.io/papers/luce_tv_excedances_temperature_path.html}}}.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
For a Luce permutation with rates $e^{\beta a(i)}$ and $\beta\ge0$, departure from uniformity and the freezing of local ranks for the linear profile $a(i)=1-i/n$ occur
on widely separated scales of $\beta$. If the values $a(i)\in[0,1]$ have limiting variance $v$ and
$\beta\sqrt n\to\lambda<\infty$, the total-variation distance to the uniform permutation converges to
$2\Phi(\lambda\sqrt v/2)-1$; for $a(i)=i/n$ this is $2\Phi(\lambda/(4\sqrt3))-1$. At $\beta=dn$ with $d>0$ fixed,
the excedance count of the two monotone arrangements fluctuates on different scales: with the fast labels first,
$a(i)=1-i/n$, it satisfies a central limit theorem on the scale $\sqrt n$, whereas with the fast labels last it is
$\lfloor n/2\rfloor$ plus an integer of order one whose law converges along each parity of $n$, to limits that depend
on the parity. With the fast labels first the fraction of labels whose finishing position exceeds their label
converges in probability to an explicit function $f(d)$. Its limit as $d\to0$, taken after $n\to\infty$, is
$\exp(-e^{-\gamma})\approx0.570376$, where $\gamma$ is Euler's constant, although the permutation frozen at zero
temperature, the identity, has no excedances. With the fast labels last, the expected number of fixed points
converges along odd $n$ and along even $n$ to two limits that add up to one. When the values are arranged on the
linear grid $\{1-k/n:1\le k\le n\}$, some arrangement makes the expected excedance fraction tend to one if and only if
$\beta\to\infty$, and at $\beta=dn$ the least expected number of labels that are not excedances is $(\log n)/d+O(1)$;
for large $n$ the only optimal arrangements are cyclic shifts of the grid with the wrapped values in reverse order,
and the bounded term is asymptotically a nonconstant periodic function of $\log n$.
The constant in that term is $\E[1/(1+\sum_{j\ge1}B_jq^j)]$, where $q=e^{-d}$ and the $B_j$ are independent
Bernoulli$(1-q)$ variables; it equals $\log2$ at $q=1/2$ and tends to $e^{-\gamma}$ as $d\to0$.
The cycles of the same path, which change at the scale $\sqrt n$, are treated in a companion paper.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\theta_1,\dots,\theta_n>0$ and let $T_1,\dots,T_n$ be independent with
$T_i\sim\Exp(\theta_i)$. With probability one the clocks are distinct, and we
put $\sigma(i)=1+\#\{j:T_j<T_i\}$, the finishing position of label $i$. The
finishing order $\pi=\sigma^{-1}$ has the Plackett--Luce law
\[
\Pr(\pi_1,\dots,\pi_n)=\prod_{k=1}^{n}\frac{\theta_{\pi_k}}{\sum_{j\ge k}\theta_{\pi_j}},
\]
which is why $\sigma$ is called a Luce permutation~\cite{Luce,Plackett}. Fix
values $a(i)\in[0,1]$ and set $\theta_i=e^{\beta a(i)}$, with $\beta\ge0$ an
inverse temperature. The two monotone arrangements are
\[
\text{fast labels last: } a(i)=i/n,\qquad
\text{fast labels first: } a(i)=1-i/n .
\]
At $\beta=0$ the permutation is uniform. As $\beta\to\infty$ it freezes to a
single permutation when the values $a(i)$ are distinct (with ties, the labels
of equal value stay uniformly ordered among themselves): to the
reversal $i\mapsto n+1-i$ when the fast labels come last and to the identity
when they come first. With the exponential noise fixed, the log-rates move on
a straight line in $\beta$, so each pair of labels swaps its order at most
once; we call this one-parameter family the \emph{temperature path}. With
$a(i)=i/n$ the weights are geometric, $\theta_i=q^{-i}$ with $q=e^{-\beta/n}$,
the scaling $n(1-q)\approx\beta$ of a Mallows permutation~\cite{Mallows} with
parameter $q$; the two laws differ, but the analogy is a useful guide.

One example shows the two scales of this note. Take the fast labels first,
$a(i)=1-i/n$, as in Figure~\ref{fig:path}, and write $\sigma(i)$ for the
finishing position of label $i$. The values have limiting variance $1/12$, so
when $\beta\sqrt n\to\lambda<\infty$ the total-variation distance to the
uniform permutation tends to $2\Phi(\lambda/(4\sqrt3))-1$
(Theorem~\ref{thm:tv}); the theorem itself allows any values in $[0,1]$ whose
population variance converges, the limit then being $2\Phi(\lambda\sqrt v/2)-1$.
At $\beta=dn$ with $d>0$ fixed, the fraction of labels with $\sigma(i)>i$
converges in probability to an explicit $f(d)$ (Theorem~\ref{thm:exc}), and
$f(d)\to\exp(-e^{-\gamma})\approx0.570376$ as $d\to0$
(Proposition~\ref{prop:exc-zero}). That limit is taken after $n\to\infty$: the
identity, the permutation frozen at zero temperature, has no excedances.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{figures/path_scales.pdf}
\caption{The scales along one temperature path, fast labels first, $n=4000$.
Top: one sample, with the exponential noise held fixed, at
$\beta=n^{-1/2},1,\sqrt n,n$; each dot is a point $(i,\sigma(i))$, the
largest cycle is orange and its normalised length is printed below each
panel. Bottom, on a logarithmic $\beta$ axis: Monte Carlo means over $400$
permutations at each of $56$ values of $\beta$ of $L_1/n$, of the number of
cycles divided by $n$, and of the excedance fraction; and total variation to
uniform at $n=4000$, estimated from $2400$ exact likelihood ratios at each
value (dots). The smooth purple curve is the asymptotic profile
$2\Phi(\beta\sqrt n/(4\sqrt3))-1$ of Theorem~\ref{thm:tv}, a limit as
$\beta\sqrt n$ converges, drawn as a reference, not the finite-$n$ distance.
The dashed blue curve is the fixed-$\beta$ excedance limit (shown for
$\beta\le n/10$), and the dash-dotted curve is the profile $f(\beta/n)$ of
Theorem~\ref{thm:exc}. The dotted grey line at $0.624$ is $\E L_1/n$ under
the Poisson--Dirichlet law; the cycle curves belong to the companion
paper~\cite{Cycles}, from which the figure is reproduced.}
\label{fig:path}
\end{figure}

Different statistics change at different scales of $\beta$
(Figure~\ref{fig:path}). Total variation to uniform makes its transition at
$\beta\sim n^{-1/2}$ (Section~\ref{sec:tv}). For fixed $\beta$ the permuton
limit is non-uniform with an explicit density (Borga, Chatterjee and
Diaconis~\cite{BCD}). The cycles change at $\beta\sim\sqrt n$, leaving the
Poisson--Dirichlet regime proved for slowly growing temperatures by
Long~\cite[Theorem~1.1 and Corollary~10.5]{Long}. Above that threshold, with $d=\beta/n\le1$, the expected
length of the cycle through any specified label is of order
$d^{-2}=n^2/\beta^2$; this is the scale studied in the companion
paper~\cite{Cycles}. Local excedances freeze at $\beta\sim n$
(Section~\ref{sec:exc}), and the permutation freezes completely at
$\beta=n\log n$, with a Gumbel profile~\cite[Proposition~11.4]{Cycles}. These are not all first
departures from uniform behaviour: the excedance fraction already changes
when $\beta$ is fixed and nonzero. The two scales treated here are two at which an exact limiting profile follows from elementary arguments, local
asymptotic normality at $\beta\sim n^{-1/2}$ and a local coupling at
$\beta\sim n$; the two sections share no argument, and neither needs the
matching estimates on which the cycle results rest. Subsection~\ref{sec:exc-fluct}
adds the fluctuations of the excedance count at $\beta\sim n$, on the scale
$\sqrt n$ with the fast labels first and of order one with the fast labels
last, and Subsection~\ref{sec:exc-optarr} asks which arrangement of the values
makes the most labels excedances. Section~\ref{sec:mallows}
gives the corresponding total-variation profile for Mallows permutations,
Section~\ref{sec:numerics} collects numerical checks, and
Section~\ref{sec:open} lists open problems.

The answer to that question is the main result of Section~\ref{sec:exc}. Take
the values on the grid $\{1-k/n:1\le k\le n\}$ and $\beta=dn$, and put
$q=e^{-d}$ and $c=1-q$. For the number $N_n$ of excedances, the two monotone
arrangements and the best one compare as follows.
\begin{center}
\begin{tabular}{lll}
\toprule
Arrangement & $N_n$ & \\
\midrule
fast labels first & $nf(d)+O_{\mathbb P}(\sqrt n)$, Gaussian fluctuations & Theorem~\ref{thm:exc-clt}\\
fast labels last & $\lfloor n/2\rfloor+O_{\mathbb P}(1)$, limit laws depending on parity & Theorem~\ref{thm:exc-last}\\
best arrangement & $\E N_n=n-(\log n)/d+O(1)$ & Propositions~\ref{prop:exc-arr}, \ref{prop:exc-opt}\\
\bottomrule
\end{tabular}
\end{center}
So the macroscopic arrangement does not decide the excedance fraction at this
scale: shifting the fast-first values cyclically by about $(\log n)/d$
positions leaves only $O(\log n)$ labels that are not excedances, and no
arrangement does better by more than a constant. For large $n$ the optimum is
described exactly (Theorem~\ref{prop:exc-eventual}). Every optimal arrangement
is a cyclic shift $E_h$ of the grid in which the $h$ values that wrap around
appear in reverse order, and the least expected number of labels that are not
excedances is
\[
\frac{\log n}d+\frac{\log(Kc)}d+v_n+\frac{q^{v_n}}c+O\Bigl(\frac{\log n}n\Bigr),
\]
where $v_n=\lceil t_n\rceil-t_n$ and $t_n=\log(nKc)/d$. The bounded term thus
oscillates with $\log n$ and has no limit. The constant $K$ has a closed form
(Proposition~\ref{prop:K}): if $R$ is the rank of the first of independent
exponential clocks with rates $1,q,q^2,\dots$, and the $B_j$ are independent
Bernoulli$(1-q)$ variables, then
\[
K=\E q^{R-1}=\E\Bigl[\frac1{1+\sum_{j\ge1}B_jq^j}\Bigr].
\]
At $q=1/2$ the sum is a uniform variable written in binary, so $K=\log2$; and
$K\to e^{-\gamma}$ as $d\to0$, so that the limit $\exp(-e^{-\gamma})$ of the
excedance fraction above is $e^{-K}$ with $K$ taken in the same limit.
Finally, Proposition~\ref{prop:shift} identifies the optimal shift: away from
windows of width $O(1/n)$ around the integers it is $\lceil u_n\rceil$, where
$u_n=t_n-t_n/(dn)$, and for infinitely many $n$ this differs from
$\lceil t_n\rceil$, the shift that minimizes the leading approximation
$h+nKq^h$ to the cost.

\section{Total variation to uniform: the scale \texorpdfstring{$\beta\sim n^{-1/2}$}{beta ~ 1/sqrt(n)}}\label{sec:tv}

In this section the arrangement plays no role. For each $n$ take values
$a_{n,1},\dots,a_{n,n}\in[0,1]$ and $\beta=\beta_n\ge0$, and let $P_\beta$ be
the Plackett--Luce law of the finishing order $\pi$ with rates
$\theta_i=e^{\beta a_i}$. Let $U$ be the uniform law, and $v_n=\frac1n\sum_i(a_i-\bar a)^2$
the population variance of the values. Since $U$ is invariant under
relabelling, $\TV(P_\beta,U)$ depends only on the multiset of values.

\begin{theorem}[Total-variation profile]\label{thm:tv}
Suppose $v_n\to v\in[0,1/4]$ and $\beta_n\sqrt n\to\lambda\in[0,\infty]$. If
$\lambda<\infty$ then
\[
\TV(P_{\beta_n},U)\longrightarrow2\Phi\bigl(\lambda\sqrt v/2\bigr)-1 .
\]
If $\lambda=\infty$ and $v>0$, the distance tends to one. For $a(i)=i/n$, so
that $v=1/12$, the limit is $2\Phi(\lambda/(4\sqrt3))-1$.
\end{theorem}

\begin{proof}[Proof for $\lambda<\infty$]
\emph{An exact identity.} Let $R_k=\{\pi_k,\dots,\pi_n\}$ be the labels not
yet finished at step $k$, $m_k=n-k+1$, and
$K_R(\beta)=\log\bigl(|R|^{-1}\sum_{j\in R}e^{\beta a_j}\bigr)$. Since
$n!=\prod_km_k$,
\[
\frac{\dd P_\beta}{\dd U}(\pi)=n!\,P_\beta(\pi)=e^{\mathcal L},\qquad
\mathcal L=\sum_{k=1}^n\bigl(\beta a_{\pi_k}-K_{R_k}(\beta)\bigr),
\]
and $\TV(P_\beta,U)=\E_U[(1-e^{\mathcal L})^+]$.

\emph{Expansion.} $K_R$ is the cumulant generating function of a variable
uniform on the values in $R$, which lie in $[0,1]$. Every tilted third central
moment of such a variable is at most one in absolute value, so
$K_R(\beta)=\beta\mu_R+\beta^2\sigma_R^2/2+\varrho_R(\beta)$ with
$|\varrho_R(\beta)|\le\beta^3/6$, where $\mu_R$ and $\sigma_R^2$ are the mean
and population variance of the values in $R$. Hence
\[
\mathcal L=\beta\mathcal M_n-\frac{\beta^2}2\sum_k\sigma^2_{R_k}+O(n\beta^3),
\qquad\mathcal M_n=\sum_k\bigl(a_{\pi_k}-\mu_{R_k}\bigr),
\]
and $n\beta^3\to0$.

\emph{Quadratic variation.} Under $U$, given $\pi_1,\dots,\pi_{k-1}$, the label
$\pi_k$ is uniform on $R_k$. So $\xi_k=\beta(a_{\pi_k}-\mu_{R_k})$ is a
martingale difference sequence with $|\xi_k|\le\beta$ and conditional
variance $\beta^2\sigma^2_{R_k}$. Under $U$, $R_k$ is a uniform random subset
of size $m=m_k$, and for sampling without replacement from values in $[0,1]$
\[
\E\sigma_R^2=v_n\frac{n}{n-1}\cdot\frac{m-1}{m},\qquad\Var\sigma^2_R\le\frac Cm .
\]
For $m\ge2$, $\frac{m}{m-1}\sigma_R^2$ is the average of
$(x-y)^2/2$ over the unordered pairs in the sample; for $m=1$,
$\sigma_R^2=0$. The variance bound can be seen directly for sampling without
replacement. Put $A=m^{-1}\sum_{i\in R}a_i$ and
$B=m^{-1}\sum_{i\in R}a_i^2$, so $\sigma_R^2=B-A^2$.
For $n\ge2$, the finite-population sample-mean formula gives
$\Var A,\Var B\le1/(4m)$, since both populations lie in $[0,1]$.
Also $\Var(A^2)\le4\Var A$, because squaring is $2$-Lipschitz on $[0,1]$.
Thus
$\Var(\sigma_R^2)\le2\Var B+2\Var(A^2)\le5/(2m)$.
Hence
$\E\bigl|\frac1n\sum_k\sigma^2_{R_k}-v_n\bigr|\le\frac1n\sum_{m=1}^n(C/m+C/\sqrt m)=O(n^{-1/2})$,
and $\beta^2\sum_k\sigma^2_{R_k}\to\lambda^2v$ in probability.

\emph{Martingale central limit theorem.} The increments are bounded by
$\beta\to0$, so the conditional Lindeberg condition holds trivially, and by
the martingale central limit theorem~\cite[Corollary~3.1]{HH}
$\beta\mathcal M_n\Rightarrow N(0,\lambda^2v)$. Therefore
$\mathcal L\Rightarrow Z\sim N(-s^2/2,s^2)$ with $s=\lambda\sqrt v$.

\emph{The limit.} The function $\varphi(l)=(1-e^l)^+$ is bounded and
continuous, so $\TV\to\E\varphi(Z)$. If $s=0$, then $Z=0$ almost surely and
the limit is zero, as claimed. For $s>0$,
$\E\varphi(Z)=\Pr(Z<0)-\E[e^Z;Z<0]$. The exponential tilt
of $Z$ is $N(s^2/2,s^2)$, so $\E[e^Z;Z<0]=\Phi(-s/2)$, and
$\E\varphi(Z)=\Phi(s/2)-\Phi(-s/2)=2\Phi(s/2)-1$.
\end{proof}

\begin{proof}[Proof for $\lambda=\infty$, $v>0$]
Relabel so that $a_1\le\dots\le a_n$, and let $I$ be the number of pairs
$i<j$ with $\sigma(i)>\sigma(j)$, that is, pairs in which the label with the
larger value finishes first. Under $P_\beta$,
$\Pr(\sigma(i)>\sigma(j))=g_0(\beta(a_j-a_i))$ with $g_0(t)=1/(1+e^{-t})$,
while under $U$ it is $1/2$. Since $g_0(t)-1/2\ge c_0\min(t,1)$ for $t\ge0$,
and $\min(\beta\Delta,1)\ge\min(\beta,1)\Delta^2$ for $\Delta\in[0,1]$,
\[
G:=\E_\beta I-\E_UI\ge c_0\sum_{i<j}\min(\beta(a_j-a_i),1)\ge c_0\min(\beta,1)\,n^2v_n,
\]
using $\sum_{i<j}(a_j-a_i)^2=n^2v_n$. Under $P_\beta$ the clocks are
independent, so indicators of disjoint pairs are independent; only pairs of
pairs sharing an index covary, and there are at most $n^3$ of those, so
$\Var_\beta I\le n^3$. Under $U$, $\Var_UI=n(n-1)(2n+5)/72\le n^3/12$. The
event $\{I-\E_UI>G/2\}$ has $P_\beta$-probability at least
$1-4n^3/G^2$ and $U$-probability at most $4n^3/G^2$, by Chebyshev, and
\[
\frac{4n^3}{G^2}\le\frac{C}{\min(\beta,1)^2nv_n^2}\longrightarrow0
\]
when $\beta\sqrt n\to\infty$ and $v>0$.
\end{proof}

When $v>0$, the same test gives total variation tending to one for every
$\beta$ bounded away from zero, including fixed $\beta$ and $\beta\to\infty$,
which covers the rest of the path. The condition is needed: constant values
give the uniform permutation at every temperature.

\begin{remark}[Local asymptotic normality and riffle shuffles]\label{rem:bd}
The profile of Theorem~\ref{thm:tv} is an instance of a general principle
from Le Cam's theory of local asymptotic normality: whenever the
log-likelihood ratio of a sequence of laws against a reference law is, under
the reference law, asymptotically $N(-s^2/2,s^2)$, the total-variation
distance tends to $2\Phi(s/2)-1$, by the computation at the end of the proof
above. The profile $2\Phi(2^{-j}/(4\sqrt3))-1$ that Bayer and
Diaconis~\cite[Theorem~2]{BD} obtain for $\frac32\log_2n+j$ riffle shuffles is
the same profile as for $a(i)=i/n$ with $2^{-j}$ in place of $\beta\sqrt n$, an analogy rather
than a structural link between Luce permutations and riffle shuffles.
\end{remark}

\section{Excedances: the scale \texorpdfstring{$\beta\sim n$}{beta ~ n}}\label{sec:exc}

Take the fast labels first, label $i$ having rate $e^{\beta(1-i/n)}$, and
$\beta=dn$ with $d>0$ fixed. Write $T_i=e^{-\beta a(i)}E_i$ with $E_i$ standard exponential, and $G_i=\log E_i$.
Then $\log T_i=G_i-\beta(1-i/n)$, so up to a common constant label $i$ has the
\emph{key} $G_i+di$, and $\sigma(i)$ is the rank of its key. Let
$\mathcal E_n=\#\{i:\sigma(i)>i\}/n$ be the excedance fraction. The variable
$G=\log E$ has density $e^{g-e^g}$, $F_G(s)=\Pr(G<s)=1-\exp(-e^s)$, and
$\E G=-\gamma$, with $\gamma$ Euler's constant.

\begin{theorem}[Excedance profile]\label{thm:exc}
$\mathcal E_n\to f(d)$ in probability, where
\[
f(d)=\int_{\R}e^{g-e^g}\,\Pr\bigl(A_\infty(g)>B_\infty(g)\bigr)\dd g,
\]
and $A_\infty(g)$, $B_\infty(g)$ are independent sums of independent
Bernoulli variables,
\begin{align*}
A_\infty(g)&=\sum_{j\ge1}\mathrm{Ber}\bigl(p_j(g)\bigr),& p_j(g)&=1-\exp(-e^{g-dj}),\\
B_\infty(g)&=\sum_{j\ge1}\mathrm{Ber}\bigl(q_j(g)\bigr),& q_j(g)&=\exp(-e^{g+dj}).
\end{align*}
\end{theorem}

\begin{proof}
\emph{Exact local form.} For label $i$ let
$A_i=\#\{j>i:\text{key}_j<\text{key}_i\}$ and
$B_i=\#\{j<i:\text{key}_j>\text{key}_i\}$. Then
$\sigma(i)=1+(i-1-B_i)+A_i$, so $\sigma(i)-i=A_i-B_i$ and $i$ is an excedance
if and only if $A_i>B_i$.

\emph{The finite sums.} Given $G_i=g$, the indicators
$\ind{G_{i+j}+d(i+j)<g+di}=\ind{G_{i+j}<g-dj}$, $1\le j\le n-i$, are independent
with probabilities $p_j(g)$, and the indicators
$\ind{G_{i-j}>g+dj}$, $1\le j\le i-1$, are independent with probabilities
$q_j(g)$. So $A_i$ and $B_i$ are the truncations of $A_\infty(g)$ and
$B_\infty(g)$ to $n-i$ and $i-1$ terms.

\emph{Uniformly small tails.} $p_j(g)\le e^{g-dj}$ and
$q_j(g)\le\exp(-e^ge^{dj})$. Put
\[
\delta_K(g)=\min\Bigl(1,\sum_{j>K}\bigl(p_j(g)+q_j(g)\bigr)\Bigr).
\] Then
$\delta_K(g)\to0$ for each $g$, the probability that truncating at $K$ terms
changes $A$ or $B$ given $g$ is at most $\delta_K(g)$, and by dominated
convergence $\delta_K=\E\delta_K(G)\to0$ as $K\to\infty$, independently of
$n$ and $i$.

\emph{Mean.} Fix $\eps>0$ and $K$. Once $n$ is large enough that
$\eps n\ge K+1$, every $i$ with $\eps n\le i\le(1-\eps)n$ has
$\min(i-1,n-i)\ge K$, so $A_i$, $B_i$, $A_\infty(G_i)$ and $B_\infty(G_i)$ agree
with their truncations to $K$ terms except on an event of probability at most
$2\delta_K$, and $|\Pr(\sigma(i)>i)-f(d)|\le2\delta_K$. The labels outside this
range are a fraction at most $2\eps+1/n$, so
$\limsup_n|\E\mathcal E_n-f(d)|\le2\delta_K+2\eps$. As $K$ and $\eps$ were
arbitrary, $\E\mathcal E_n\to f(d)$.

\emph{Concentration.} Let $Y_i$ be the excedance indicator computed from the
keys of the labels $i-K,\dots,i+K$ only. Then
$\Pr(Y_i\ne\ind{\sigma(i)>i})\le\delta_K$, and $Y_i,Y_k$ are independent when
$|i-k|>2K$. So $\Var(\frac1n\sum_iY_i)\le(4K+1)/n$ and
$\E|\mathcal E_n-\frac1n\sum_iY_i|\le\delta_K$. Let $n\to\infty$ and then
$K\to\infty$.
\end{proof}

\begin{proposition}[The small-$d$ limit]\label{prop:exc-zero}
$f(d)\to\exp(-e^{-\gamma})\approx0.570376$ as $d\to0$.
\end{proposition}

\begin{proof}
Fix $g$. Then $d\,\E A_\infty(g)=d\sum_{j\ge1}F_G(g-dj)$ is a monotone
Riemann sum converging to $\int_0^\infty F_G(g-u)\dd u=\E(g-G)^+$, and
$d^2\Var A_\infty\le d^2\E A_\infty\to0$, so $dA_\infty(g)\to\E(g-G)^+$ in
$L^2$. In the same way $dB_\infty(g)\to\E(G-g)^+$. The difference of the two
limits is $g-\E G=g+\gamma$. So for $g\ne-\gamma$,
$\Pr(A_\infty>B_\infty\mid g)\to\ind{g>-\gamma}$, and by dominated
convergence $f(0+)=\Pr(G>-\gamma)=\Pr(E>e^{-\gamma})=\exp(-e^{-\gamma})$.
\end{proof}

In the subsequent limit $d\to0$, the conditional probability of a local
excedance given noise $g$ tends to $\ind{g>\E G}$ for $g\ne\E G$.
This is a limit statement, not an exact criterion at fixed $d$.

\begin{remark}[Agreement with the fixed-$\beta$ limit]\label{rem:fixed-beta}
For fixed $\beta$ the excedance fraction converges to
\[
\mathcal E_\infty(\beta)=\int_0^1\exp\bigl(-r(x)F_\beta^{-1}(x)\bigr)\dd x,
\qquad F_\beta(t)=\int_0^1\bigl(1-e^{-r(y)t}\bigr)\dd y,
\]
where $r(x)=e^{-\beta x}$ is the normalised rate at position $x$. This is the
mass above the diagonal of the Luce permuton of Borga, Chatterjee and
Diaconis~\cite{BCD}; their permuton is absolutely continuous, so the diagonal
carries no mass, and the statement follows from their permuton limit. Here
$F_\beta(t)=[\mathrm{Ein}(t)-\mathrm{Ein}(te^{-\beta})]/\beta$ with
$\mathrm{Ein}(z)=\int_0^z(1-e^{-u})u^{-1}\dd u$, and
$\mathrm{Ein}(t)=\log t+\gamma+o(1)$ as $t\to\infty$. For fixed $x\in(0,1)$
this gives $F_\beta^{-1}(x)=\exp(\beta x-\gamma+o(1))$ as $\beta\to\infty$, so
$r(x)F_\beta^{-1}(x)\to e^{-\gamma}$ and, by dominated convergence,
$\mathcal E_\infty(\beta)\to\exp(-e^{-\gamma})$. So the limits $n\to\infty$
then $\beta\to\infty$, and $\beta=dn$ then $d\to0$, agree, although the
zero-temperature permutation, the identity, has no excedances.
\end{remark}

\begin{remark}[Fast labels last]
With keys $G_i-di$ the frozen permutation is the reversal. A label at
macroscopic distance from the middle is an excedance with probability
tending to one if it lies in the first half and to zero if it lies in the
second half, so $\mathcal E_n\to1/2$ for every fixed $d>0$ in the regime
$\beta=dn$. This does not make the whole temperature path constant. At fixed
$\beta$, use the permuton integral in the preceding remark with
$r(x)=e^{\beta x}$ (a common rescaling of rates does not matter); its derivative at $\beta=0$ is $-1/72$. Indeed, write $t_\beta(x)=F_\beta^{-1}(x)$, so
$t_0(x)=-\log(1-x)$ and $\mathcal E_\infty(0)=\int_0^1(1-x)\dd x=\frac12$.
Differentiating $F_\beta(t_\beta(x))=x$ at $\beta=0$, where
$\partial_\beta F_\beta(t)=\int_0^1yte^{-t}\dd y=\frac12te^{-t}$ and
$\partial_tF_0(t)=e^{-t}$, gives $\partial_\beta t_\beta=-t_0/2$; and
$\partial_\beta r=x$. Hence, with $u=1-x$,
\[
\frac{\dd}{\dd\beta}\mathcal E_\infty\Big|_{\beta=0}
=-\int_0^1(1-x)\Bigl(x-\frac12\Bigr)t_0(x)\dd x
=\int_0^1u\Bigl(\frac12-u\Bigr)\log u\dd u=-\frac18+\frac19=-\frac1{72}.
\]
Replacing $\beta$ by $-\beta$ exchanges the two arrangements, so with the fast
labels first the derivative at $\beta=0$ is $+1/72$; a central finite
difference of the integral confirms both values numerically to six digits.
\end{remark}

\begin{proposition}[Fixed points with the fast labels last]\label{prop:fix}
Let $\sigma$ be the Luce permutation with the fast labels last, $\pi=\sigma^{-1}$, with $\beta=dn$ and $d>0$ fixed, and let
$D=A_\infty(G)-B_\infty(G)$, where $G$ has density $e^{g-e^g}$ and, given
$G=g$, the sums $A_\infty(g)$ and $B_\infty(g)$ are as in
Theorem~\ref{thm:exc}. Then the expected number of fixed points of $\pi$
converges to $\Pr(D\text{ even})$ along odd $n$ and to $\Pr(D\text{ odd})$
along even $n$. In particular the two limits add up to one. Moreover
\[
\Pr(D\text{ even})=\frac12\Bigl(1+\E\prod_{j\ge1}\bigl(1-2p_j(G)\bigr)\bigl(1-2q_j(G)\bigr)\Bigr),
\]
which tends to $\frac12$ as $d\to0$ and to $1$ as $d\to\infty$.
\end{proposition}

\begin{proof}
\emph{Reduction to the fast labels first.} With the fast labels last, label
$i$ has key $G_i-di$. Put $j=n+1-i$ and $G'_j=G_{n+1-j}$; then the key of
label $i$ is $G'_j+dj$ up to a common constant, so $\sigma(i)=\sigma'(n+1-i)$,
where $\sigma'$ is the permutation with the fast labels first built from the
independent variables $G'_j$. Since $\pi=\sigma^{-1}$, $\pi$ and $\sigma$ have the
same fixed points. Hence $i$ is a fixed point of $\pi$ if and only
if $D'_j:=\sigma'(j)-j=n+1-2j$, and
\[
\E\,\#\{i:\pi(i)=i\}=\sum_{j=1}^n\Pr\bigl(D'_j=n+1-2j\bigr).
\]
The values $m=n+1-2j$ are the integers in $[1-n,n-1]$ with the parity of
$n+1$, each taken once.

\emph{Limit of each term.} By the proof of Theorem~\ref{thm:exc},
$D'_j=A_j-B_j$, where $A_j$ and $B_j$ are the truncations of $A_\infty(G)$
and $B_\infty(G)$ to $n-j$ and $j-1$ terms. For fixed $m$ the index
$j=(n+1-m)/2$ has both $n-j$ and $j-1$ tending to infinity, so
$\Pr(D'_j=m)\to\Pr(D=m)$, by the uniformly small tails in that proof.

\emph{Domination.} Under the same coupling $|D'_j|\le A_j+B_j\le
A_\infty(G)+B_\infty(G)$, so $\Pr(D'_j=m)\le\Pr(A_\infty+B_\infty\ge|m|)$,
and $\sum_{m\in\mathbb Z}\Pr(A_\infty+B_\infty\ge|m|)\le1+2\,\E(A_\infty+B_\infty)$.
This is finite: since $\E e^{-tE}=1/(1+t)$ for a standard exponential $E$,
\[
\E A_\infty=\sum_{j\ge1}\frac{e^{-dj}}{1+e^{-dj}}\le\frac1{e^d-1},\qquad
\E B_\infty=\sum_{j\ge1}\frac1{1+e^{dj}}\le\frac1{e^d-1}.
\]
Dominated convergence over $m$ gives
$\E\,\#\{i:\pi(i)=i\}\to\sum_{m\equiv n+1\ (2)}\Pr(D=m)$, which is
$\Pr(D\text{ even})$ for odd $n$ and $\Pr(D\text{ odd})$ for even $n$.

\emph{The parity formula.} Given $G=g$, $(-1)^D=(-1)^{A_\infty+B_\infty}$ is a
product of independent factors with means $1-2p_j(g)$ and $1-2q_j(g)$; the
product converges because $\sum_j(p_j+q_j)<\infty$. Taking expectations gives
the formula for $\Pr(D\text{ even})=\frac12(1+\E(-1)^D)$.

\emph{The limits in $d$.} As $d\to\infty$, for fixed $g$,
$\sum_j(p_j(g)+q_j(g))\le e^g/(e^d-1)+\sum_{j\ge1}\exp(-e^{g+dj})\to0$, so
the product tends to $1$. As $d\to0$, fix $g\ne0$. If $g>0$, the indices
$j\ge1$ with $g-dj\in[-\log2,0]$ number at least $(\log2)/d-1$, and for them
$p_j(g)\in[1-e^{-1/2},1-e^{-1}]$, so $|1-2p_j(g)|\le0.27$. If $g<0$, the
indices $j\ge1$ with $g+dj\in[-\log2,0]$ number at least
$\min(\log2,|g|)/d-1$, and for them $q_j(g)\in[e^{-1},e^{-1/2}]$, so
$|1-2q_j(g)|\le0.27$. Every other factor has absolute value at most one, so
the product tends to $0$. In both limits the product is bounded by one in
absolute value, and dominated convergence in $g$ finishes the proof.
\end{proof}

\begin{remark}[The reflected limits]
For $d\le1$, and by its proof for every fixed $d>0$, the companion
paper~\cite[Theorem~2.5]{Cycles} describes the odd cycles of $\pi$ through two reflections $S_d\circ r_0$ (odd $n$) and $S_d\circ
r_{1/2}$ (even $n$) of a bijection $S_d$ of $\mathbb Z$, where
$r_a(i)=2a-i$ and $S_d(i)-i$ has the law of $D$ for every $i$. Fixed points
are cycles of length one, and the computation above, applied to $S_d$
directly, gives expected fixed-point counts $\Pr(D\text{ even})$ for
$S_d\circ r_0$ and $\Pr(D\text{ odd})$ for $S_d\circ r_{1/2}$: a point $i$
is fixed by $S_d\circ r_a$ exactly when $S_d(j)-j=2a-2j$ for $j=2a-i$. So the
two reflected limits have expected fixed-point counts adding up to exactly
one. The identity says nothing about the number of longer odd cycles.
\end{remark}

\subsection{Fluctuations}\label{sec:exc-fluct}

Throughout this subsection and the next, $d>0$ is fixed unless said otherwise, and
$N_n=n\mathcal E_n$ is the number of excedances. Let $(G_k)_{k\in\Z}$ be
independent with density $e^{g-e^g}$, give position $k$ the key $G_k+dk$, and
for an interval $I$ of integers (finite or not) and $i\in I$ put
\[
D_i^I=\#\{k\in I:k>i,\ G_k+dk<G_i+di\}-\#\{k\in I:k<i,\ G_k+dk>G_i+di\},
\qquad D_i=D_i^{\Z}.
\]
By the proof of Theorem~\ref{thm:exc}, with the fast labels first the vector
$(\sigma(i)-i)_{1\le i\le n}$ has the law of $(D_i^{[1,n]})_{1\le i\le n}$, and
$D_i$ has the law of the variable $D=A_\infty(G)-B_\infty(G)$ of
Proposition~\ref{prop:fix}. A shift of all positions adds a common constant
to all keys, so $(D_{i+1})_{i\in\Z}$ has the law of $(D_i)_{i\in\Z}$.

\begin{lemma}[Displacement tails]\label{lem:disp-tail}
Put $c_d=2/(1-e^{-d})$. For $h\ge1$ the keys of two positions at distance $h$
are inverted with probability $1/(1+e^{dh})\le e^{-dh}$. For $r\ge0$,
$\Pr(|D_i^I|\ge r)\le c_de^{-dr}$, and if $[i-r,i+r]\subset I$ then
$\Pr(D_i^I\ne D_i)\le c_de^{-dr}$.
\end{lemma}

\begin{proof}
With $G_k=\log E_k$, the key at $i+h$ is below the key at $i$ if and only if
$E_{i+h}e^{dh}<E_i$, which has probability $1/(1+e^{dh})$. For $r=0$ both bounds hold because
$c_d>1$; let $r\ge1$. Since $D_i^I$ is
a difference of two nonnegative counts, $|D_i^I|\ge r$ forces $r$ inverted
pairs on one side of $i$, and then one of them is at distance at least $r$;
a union bound over distances $h\ge r$ on both sides gives
$2\sum_{h\ge r}e^{-dh}=c_de^{-dr}$. If $[i-r,i+r]\subset I$, then $D_i^I$ and
$D_i$ differ only if some pair $\{i,k\}$ with $|k-i|>r$ is inverted, which has
probability at most $2\sum_{h>r}e^{-dh}\le c_de^{-dr}$.
\end{proof}

\begin{theorem}[Central limit theorem, fast labels first]\label{thm:exc-clt}
Take the fast labels first and $\beta=dn$. Put $Y_i=\ind{D_i>0}$, so that
$\E Y_i=f(d)$. The series
\[
\sigma_d^2=\sum_{j\in\Z}\Cov(Y_0,Y_j)
\]
converges absolutely, $0<\sigma_d^2<\infty$, $\E N_n=nf(d)+O(1)$,
$\Var N_n=n\sigma_d^2+o(n)$, and
$\sqrt n\,(\mathcal E_n-f(d))\Rightarrow N(0,\sigma_d^2)$.
\end{theorem}

\begin{proof}
\emph{Covariances.} Write $Y_i^{(r)}=\ind{D_i^{[i-r,i+r]}>0}$, a function of
the keys at $i-r,\dots,i+r$; by Lemma~\ref{lem:disp-tail},
$\Pr(Y_i^{(r)}\ne Y_i)\le c_de^{-dr}$. For $j\ne0$ let $r=\lfloor|j|/3\rfloor$.
Then $2r<|j|$, so $Y_0^{(r)}$ and $Y_j^{(r)}$ are independent, and since
$|XY-X'Y'|\le|X-X'|+|Y-Y'|$ for indicators,
$|\Cov(Y_0,Y_j)|\le4c_de^{-d\lfloor|j|/3\rfloor}$. The covariances are
absolutely summable, and by stationarity
$\Var\sum_{i=1}^nY_i=\sum_{|j|<n}(n-|j|)\Cov(Y_0,Y_j)=n\sigma_d^2+o(n)$.

\emph{Boundary.} Label $i$ is an excedance exactly when
$D_i^{[1,n]}>0$, and $[i-r_i,i+r_i]\subset[1,n]$ for
$r_i=\min(i-1,n-i)$. By Lemma~\ref{lem:disp-tail} and the triangle inequality
in $L^2$,
$\bigl\|N_n-\sum_{i=1}^nY_i\bigr\|_2\le\sum_{i=1}^n(c_de^{-dr_i})^{1/2}\le
2c_d^{1/2}/(1-e^{-d/2})$, which is bounded in $n$. Hence
$\E N_n=nf(d)+O(1)$ and $\Var N_n=n\sigma_d^2+o(n)$.

\emph{Positive variance.} Condition on the unordered pair of keys
$\{G_i+di,G_{i+1}+d(i+1)\}$ for each odd $i<n$, and on the remaining key if
$n$ is odd. The ranks occupied by each pair are then determined, the
assignments within different pairs are conditionally independent, and the
contribution of the pair $(i,i+1)$ to $N_n$ depends only on its own
assignment. Rescale the clocks to $T_k=e^{dk}E_k$ (a common factor changes
nothing), and let $H_i$ be the event that $T_i,T_{i+1}\in[e^{di},e^{d(i+1)}]$,
every $T_k$ with $k<i$ lies below $e^{di}$ and every $T_k$ with $k>i+1$ lies
above $e^{d(i+1)}$. It is measurable for the conditioning and
\[
\Pr(H_i)\ge\bigl(e^{-1}-e^{-e^d}\bigr)\bigl(e^{-e^{-d}}-e^{-1}\bigr)
\prod_{h\ge1}\bigl(1-e^{-e^{dh}}\bigr)\exp\Bigl(-\sum_{h\ge1}e^{-dh}\Bigr)=:\eta_d>0 .
\]
On $H_i$ the pair occupies ranks $i,i+1$, so its contribution is $1$ if the
two clocks are swapped and $0$ otherwise. Given the unordered values
$x<y$ (normalised by $e^{di}$, so $x,y\in[1,e^d]$), the two assignments have
density ratio $\exp\bigl((y-x)(1-e^{-d})\bigr)\in[1,e^{(e^d-1)(1-e^{-d})}]$, so the
conditional variance of the contribution is at least a constant $v_d>0$. By
the law of total variance, $\Var N_n\ge\lfloor n/2\rfloor\eta_dv_d$, and therefore
$\sigma_d^2\ge\eta_dv_d/2>0$.

\emph{Gaussian limit.} Let $r=\lceil4\log n/d\rceil$. By
Lemma~\ref{lem:disp-tail} the centred sums of $Y_i$ and of $Y_i^{(r)}$ over
$[1,n]$ differ by at most $2n(c_de^{-dr})^{1/2}=O(1/n)$ in $L^2$. The
sequence $(Y_i^{(r)})$ is $2r$-dependent. Cut $[1,n]$ into consecutive blocks
of $\lfloor n^{1/3}\rfloor$ sites separated by gaps of $2r$ sites, discarding
a final incomplete block. The retained block sums are independent and bounded
by $n^{1/3}$. The omitted sites number $O(n^{2/3}r+n^{1/3})$, and a sum of
bounded $2r$-dependent variables over $m$ sites has variance at most
$m(4r+1)$, so the omitted part has variance $O(n^{2/3}\log^2n)=o(n)$. Hence
the retained part has variance $n\sigma_d^2+o(n)$, the Lindeberg condition
holds trivially because each block sum is $o(\sqrt n)$, and the retained
centred sum divided by $\sqrt n$ converges to $N(0,\sigma_d^2)$. The
$L^2$ comparisons above, and $\E N_n=nf(d)+O(1)$, transfer the limit to
$(N_n-nf(d))/\sqrt n$.
\end{proof}

\begin{theorem}[Fast labels last: no Gaussian fluctuations]\label{thm:exc-last}
Take the fast labels last, $\beta=dn$, and $n=2m+\omega$ with
$\omega\in\{0,1\}$. Let
\[
B_\omega=\sum_{z\in\Z}\Bigl(\ind{D_z>1+\omega-2z}-\ind{2z>1+\omega}\Bigr).
\]
The sum has almost surely finitely many nonzero terms, $B_\omega$ has
moments of all orders, and $N_n-m\to B_\omega$ along each parity of $n$, in
total variation with error $O(ne^{-dn/4})$, and under the common-key coupling
($N_n$ and $B_\omega$ built from the same keys, as in the proof) in every
$L^p$, $1\le p<\infty$, with error $O(ne^{-dn/(4p)})$.
Moreover $\Var B_\omega>0$,
\[
\E B_0=-\tfrac12\Pr(D\text{ odd}),\qquad \E B_1=\tfrac12\Pr(D\text{ odd}),
\]
and $\Var N_n\to\Var B_\omega$, so $n\Var(\mathcal E_n)\to0$.
\end{theorem}

\begin{proof}
\emph{Reduction.} As in the proof of Proposition~\ref{prop:fix}, label $i$
of the permutation with the fast labels last has the rank of position
$j=n+1-i$ in the fast-first order. Index those positions by $z=j-m$, which
runs over $I_m=[1-m,m+\omega]$; ranks shift with positions, so
$\sigma(i)-j=D_z^{I_m}$ in law, jointly in $z$. Label $i$ is an excedance
when $j+D_z^{I_m}>n+1-j$, that is when $D_z^{I_m}>t_z:=1+\omega-2z$. The
frozen reversal ($D\equiv0$) has exactly $m$ excedances, the $z\in I_m$
with $t_z<0$, so
$N_n-m=\sum_{z\in I_m}\bigl(\ind{D_z^{I_m}>t_z}-\ind{t_z<0}\bigr)$ in law.

\emph{Tails.} A summand, finite or infinite, is nonzero only if $D$ and $0$
lie on different sides of the threshold, which forces $|D_z^{I}|\ge
\max(|t_z|,1)$. By Lemma~\ref{lem:disp-tail} these probabilities are at most
$c_de^{-d\max(|t_z|,1)}$, which is summable in $z$. So $B_\omega$ has finitely
many nonzero terms almost surely, $\E\sum_z|\text{summand}_z|<\infty$, and
$\|B_\omega\|_p\le\sum_z(c_de^{-d\max(|t_z|,1)})^{1/p}<\infty$.

\emph{Coupling.} Use the same keys on $I_m\subset\Z$. For $|z|\le m/2$ the
distance from $z$ to the complement of $I_m$ is at least $m/2-1$, so
$\Pr(D_z^{I_m}\ne D_z)\le c_de^{-d(m/2-1)}$. For $|z|>m/2$ we have
$|t_z|\ge m-2$, and both summands vanish except with probability at most
$2c_de^{-d(m-2)}$; summed over these $z$ this is a geometric tail of the same order.
A union bound gives $\Pr(N_n-m\ne B_\omega)=O(me^{-dm/2})$. Each summand
difference lies in $\{-1,0,1\}$, so its $L^p$ norm is its probability of being
nonzero to the power $1/p$, and summing these gives an $L^p$ error
$O(me^{-dm/(2p)})$. In particular $\Var N_n\to\Var B_\omega<\infty$.

\emph{Mean.} By stationarity each $D_z$ has the law of $D$, and the summands
are absolutely summable in expectation, so
$\E B_\omega=\E\sum_{t\equiv1+\omega\,(2)}\bigl(\ind{D>t}-\ind{0>t}\bigr)$,
the sum running over integers $t$ of the parity of $1+\omega$. For a given
value of $D$ the inner sum counts, with sign, the thresholds of that parity
lying in $[0,D)$ or $[D,0)$; it equals $\lfloor D/2\rfloor$ when $\omega=0$ (odd
thresholds) and $\lceil D/2\rceil$ when $\omega=1$ (even thresholds). Since
$\E A_\infty=\E B_\infty=\sum_{h\ge1}(1+e^{dh})^{-1}$ (proof of
Proposition~\ref{prop:fix}), $\E D=0$, and
$\E\lfloor D/2\rfloor=-\frac12\Pr(D\text{ odd})$,
$\E\lceil D/2\rceil=\frac12\Pr(D\text{ odd})$.

\emph{Positive variance.} Index ranks by $I_m$ as well, so that the rank of
position $z$ is $z+D_z^{I_m}$, and let $z_0=0$ if $\omega=0$ and $z_0=1$ if
$\omega=1$. Condition on all keys other than those at $z_0,z_0+1$ and on the
unordered pair of these two keys. The two positions then occupy known ranks
$a<b$, and the other summands are fixed. The thresholds are
$t_{z_0}=1-\omega$ and $t_{z_0+1}=-1-\omega$, so in both parities the two
positions contribute to $N_n$ $\ind{a>1}+\ind{b>0}$ when $z_0$ takes rank $a$, and
$\ind{b>1}+\ind{a>0}$ after exchanging the two keys; the difference is
$\ind{a=1}-\ind{b=1}$. Let $H$ be the event of the previous proof for the pair
$z_0,z_0+1$ (both clocks between the natural clocks of $z_0$ and $z_0+1$, all
other clocks on their own sides). On $H$, $(a,b)=(z_0,z_0+1)$, exactly one of
$a,b$ equals $1$, and the exchange changes $N_n$ by exactly one. The event $H$
is measurable for the conditioning, has probability at least $\eta_d$ for every
$m\ge1$, and the exchange has conditional probability bounded away from $0$ and
$1$ as before. Hence $\Var N_n\ge\eta_dv_d$ for every $n\ge2$, and
$\Var B_\omega=\lim\Var N_n\ge\eta_dv_d>0$.
\end{proof}

\begin{corollary}[Excedances and anti-excedances balance]\label{cor:exc-balance}
With the fast labels last and $\beta=dn$,
$\E\#\{i:\sigma(i)>i\}-\E\#\{i:\sigma(i)<i\}\to0$. Equivalently
$\E N_n-\frac n2\to-\frac12\lim\E\#\{i:\sigma(i)=i\}$ along each parity of
$n$, the limit of the expected number of fixed points being the one in
Proposition~\ref{prop:fix}.
\end{corollary}

\begin{proof}
For even $n$, $\E N_n-\frac n2=\E N_n-m\to-\frac12\Pr(D\text{ odd})$; for odd $n$,
$\E N_n-\frac n2\to\frac12\Pr(D\text{ odd})-\frac12=-\frac12\Pr(D\text{ even})$.
Compare with Proposition~\ref{prop:fix} (where $\sigma$ and $\pi$ have the same
fixed points) and use that excedances, anti-excedances and fixed points add up
to $n$.
\end{proof}

\subsection{Optimal arrangements}\label{sec:exc-optarr}

We now let the arrangement of the values vary.

\begin{proposition}[Arrangements]\label{prop:exc-arr}
Let the values $a(i)$ be any permutation of $\{1-k/n:1\le k\le n\}$ (or, for
(iii), any values in $[0,1]$), and $\beta=\beta_n$.
\begin{enumerate}[label=(\roman*)]
\item If $\beta_n>1$, the cyclic shift $a(i)=1-p(i)/n$, where $p(i)\in[1,n]$
and $p(i)\equiv i+h\pmod n$, with $h=\lceil n/\sqrt{\beta_n}\rceil$, has
$\E(1-\mathcal E_n)\le h/n+n/(h\beta_n)\le 2/\sqrt{\beta_n}+1/n$.
\item If $\beta=dn$ with $d>0$ fixed and $h=\lceil(\log n)/d\rceil$, the same
shift has $\E(1-\mathcal E_n)\le(h+c_d)/n=O((\log n)/n)$.
\item For every arrangement and every $n\ge4$,
$\E\mathcal E_n\le1-e^{-\beta}/40$.
\end{enumerate}
Hence the largest limiting excedance fraction over arrangements of the grid
$\{1-k/n\}$ is $1$ if and only if $\beta_n\to\infty$.
\end{proposition}

\begin{proof}
(i) Label $i\le n-h$ has the value, and so the key, of fast-first position
$p(i)=i+h$, and it fails to be an excedance only if the displacement of
position $i+h$ in the fast-first order on $[1,n]$, with $d_n=\beta_n/n$, is at
most $-h$. That forces at least $h$ inverted pairs with earlier positions,
whose expected number is at most
$\sum_{k\ge1}(1+e^{d_nk})^{-1}\le1/(e^{d_n}-1)\le n/\beta_n$. Markov's
inequality and the at most $h$ remaining labels give the bound.
(ii) As in (i), with Lemma~\ref{lem:disp-tail} in place of Markov's inequality:
each label $i\le n-h$ fails with probability at most $c_de^{-dh}\le c_d/n$.
(iii) Let $U=\{i:i>n/2\}$ and consider the first $k=\lfloor n/4\rfloor$
finishers. Before each of them at least $n/4$ labels of $U$ remain among at
most $n$, and the rates differ by a factor at most $e^\beta$, so by the
sequential description of the Luce law each of these finishers lies in $U$
with conditional probability at least $1/(1+4e^\beta)\ge e^{-\beta}/5$. A label
$i\in U$ that finishes in position $s\le n/4<i$ is not an excedance. So
$\E(n-N_n)\ge\lfloor n/4\rfloor e^{-\beta}/5\ge ne^{-\beta}/40$ for $n\ge4$.
\end{proof}

The shift in (ii) is optimal up to an additive constant.

\begin{proposition}[The least number of non-excedances]\label{prop:exc-opt}
Let $\beta=dn$ with $d>0$ fixed, put $q=e^{-d}$ and $c=1-q$, and let $L_n$ be the
least value of $\E(n-N_n)$, the expected number of labels $i$ with $\sigma(i)\le i$,
over the arrangements of the grid $\{1-k/n:1\le k\le n\}$. With
$S_n=(1+\log(ndc))/d$,
\[
\frac{nS_n}{n+S_n}\le L_n\le\Bigl\lceil\frac{\log n}d\Bigr\rceil+c_d
\]
for all $n$ large enough, depending on $d$. In particular
$L_n=(\log n)/d+O_d(1)$.
\end{proposition}

\begin{proof}
The upper bound is Proposition~\ref{prop:exc-arr}(ii). For the lower bound,
give fast-first position $j\in[1,n]$ the value $1-j/n$, so that its rate is
proportional to $q^j$, and let $R_j$ be the finishing position of the label
placed there. An arrangement places label $i$ at a position $p(i)$, for a
permutation $p$; then $\sigma(i)=R_{p(i)}$ and
\[
\E(n-N_n)=\sum_{i=1}^nF_{i,p(i)},\qquad F_{ij}=\Pr(R_j\le i).
\]
If $j\ge i$ and the clock at $j$ rings first among the positions $i,\dots,n$,
at most $i-1$ clocks ring before it, so $R_j\le i$. If $j<i$ and the clock at
$j$ rings before every clock at the positions $i,\dots,n$, then $R_j\le i-1$.
Since $\sum_{k=i}^nq^k\le q^i/c$, for $h\ge0$ and $r\ge1$
\[
F_{i,i+h}\ge\frac{q^{i+h}}{\sum_{k=i}^nq^k}\ge cq^h,\qquad
F_{i,i-r}\ge\frac{q^{i-r}}{q^{i-r}+\sum_{k=i}^nq^k}\ge\frac c{c+q^r}.
\]
We show that $F_{i,i+h}\ge(S_n-h)/(n+S_n)$ for every $i$ and every shift $h$
with $1\le i+h\le n$, once $n$ is large. Since $\sum_i(p(i)-i)=0$, summing
these bounds over $i$ with $h=p(i)-i$ gives $L_n\ge nS_n/(n+S_n)$.

For $h\ge0$, use $e^y\ge e\cdot y$ for real $y$ (the tangent line at $y=1$). With
$y=d(S_n-h)$ and $e^{dS_n}=e\,ndc$ it gives
$ncq^h=nce^{-dS_n}e^{d(S_n-h)}\ge S_n-h$, and so
$(n+S_n)cq^h\ge S_n-h$ once $S_n\ge0$. For $h=-r$ with $1\le r\le n-1$, the
bound $c/(c+q^r)\ge(S_n+r)/(n+S_n)$ is equivalent to $c(n-r)\ge(S_n+r)q^r$.
If $r\le n/2$, the left side is at least $cn/2$ and the right side at most
$S_n+1/(ed)$, since $rq^r\le1/(ed)$; as $S_n=O(\log n)$, the inequality holds
for large $n$. If $r>n/2$, the left side is at least $c$ and the right side at
most $(S_n+n)q^{n/2}\to0$. Finally $nS_n/(n+S_n)\ge S_n-S_n^2/n=(\log
n)/d+O_d(1)$.
\end{proof}

For large $n$ the optimal arrangements and the bounded term can be described exactly. As in the
last proof, give fast-first position $j\in[1,n]$ the rate $q^j$, let $R_j$ be its finishing position,
$F_{ij}=\Pr(R_j\le i)$, and describe an arrangement by the permutation $p$ that places label $i$ at
position $p(i)$, so that its cost is $\sum_iF_{i,p(i)}$. For $0\le h<n$ let $E_h$ be the arrangement
\[
p=(h+1,h+2,\dots,n,\;h,h-1,\dots,1),
\]
the cyclic shift by $h$ with the $h$ wrapped positions in reverse order.

\begin{theorem}[Eventual form of the optimal arrangements]\label{prop:exc-eventual}
Let $\beta=dn$ with $d>0$ fixed, $q=e^{-d}$, $c=1-q$ and $L_n$ as in
Proposition~\ref{prop:exc-opt}. Let $(Z_k)_{k\in\Z}$ be independent with $Z_k\sim\Exp(q^k)$ and
\[
K=\int_0^\infty\Pr\bigl(\#\{k\le0:Z_k>t\}>\#\{k\ge1:Z_k\le t\}\bigr)\dd t .
\]
Then $c\le K\le1/c$, and the following hold.
\begin{enumerate}[label=(\roman*)]
\item For all $n$ large enough, depending on $d$, every arrangement attaining $L_n$ is $E_h$ for some $h$.
\item $L_n=\min_{h\in\mathbb Z_{\ge0}}\bigl(h+nKq^h\bigr)+O_d((\log n)/n)$. Equivalently, with
$t_n=\log(nKc)/d$ and $v_n=\lceil t_n\rceil-t_n$,
\[
L_n=\frac{\log n}d+\frac{\log(Kc)}d+v_n+\frac{q^{v_n}}c+O_d\Bigl(\frac{\log n}n\Bigr).
\]
\end{enumerate}
The function $\varphi(v)=v+q^v/c$ is strictly convex on $[0,1]$ with $\varphi(0)=\varphi(1)=1/c$, and
the fractional parts $v_n$ are dense in $[0,1]$, so $L_n-(\log n)/d$ has no limit; its limit points
form the interval $\log(Kc)/d+\varphi([0,1])$.
\end{theorem}

\begin{proof}
Constants $C$ depend on $d$ only; ``$n$ large'' means $n\ge n_0(d)$.

\emph{Slow positions.} Scale time by $q^{-i}$: position $i+k$ becomes the clock $Z_k$, $1-i\le k\le n-i$.
For $h\ge1$ and $i+h\le n$, $R_{i+h}\le i$ exactly when $Z_h$ is below the $i$th smallest $M$ of the
other clocks, so $F_{i,i+h}=\E(1-e^{-q^hM})$. Almost surely only finitely many $Z_k$, $k\ge1$, ring
before any fixed time, since $\sum_{k\ge1}\Pr(Z_k\le t)\le t/c$. Let $K_i$ be the mean of the $i$th
smallest of the clocks $Z_k$, $k\ge1-i$. It exceeds $t$ exactly when
$\#\{1-i\le k\le0:Z_k>t\}>\#\{k\ge1:Z_k\le t\}$. This event grows with $i$ and requires some $Z_k>t$
with $k\le0$, which has probability at most $B(t)=\sum_{a\ge0}e^{-tq^{-a}}$; here $\int_0^\infty
B=1/c$ and $\int_0^\infty2tB(t)\dd t=2/(1-q^2)$. Hence $K_i$ increases to $K\le1/c$, $K\ge K_1=c$
(the minimum of $Z_k$, $k\ge0$, has rate $1/c$), and $K-K_i\le\int\sum_{a\ge i}e^{-tq^{-a}}\dd t=q^i/c$.
Moreover $M$ is at least this order statistic, and, at any threshold $t$, $M>t$ while that order statistic is at most $t$ only if one of the omitted clocks
($k=h$ and $k>n-i$, of total rate at most $q^h/c$) rings before $t$ while some $Z_k$, $k\le0$, exceeds $t$;
so $K_i\le\E M\le K_i+(q^h/c)\int tB$, and $\E M^2\le2/(1-q^2)$. Since $0\le x-(1-e^{-x})\le x^2/2$,
\begin{equation}\label{eq:slow}
F_{i,i+h}=K_iq^h+O(q^{2h}),\qquad \Pr(R_{i+h}=i)=(K_i-qK_{i-1})q^h+O(q^{2h})\quad(K_0=0),
\end{equation}
uniformly in $i$ and $n$, the second from $F_{i,i+h}-F_{i-1,(i-1)+(h+1)}$. Both coefficients are at least
$c^2$, since $K_i-qK_{i-1}\ge cK_i$. So there is $h_0$ such that for $h_0\le h<h'$ and $i+h'\le n$
\begin{equation}\label{eq:slowdiff}
F_{i,i+h}-F_{i,i+h'}\ge\tfrac{c^3}2q^h,\qquad \Pr(R_{i+h}=i)-\Pr(R_{i+h'}=i)\ge\tfrac{c^3}2q^h,\qquad
\Pr(R_{i+h}=i)\ge\tfrac{c^2}2q^h .
\end{equation}
For $r\ge1$ the bound $F_{i,i-r}\ge c/(c+q^r)$ of the last proof gives $1-F_{i,i-r}\le q^r/c$ and
$F_{i,i-r}\ge c/(c+q)=c$.

\emph{Late ranks of fast positions.} We show that $\Pr(R_i\ge r)<\Pr(R_j=r)$ whenever $i<j<r\le n$ and
$m=r-j\ge m_0(d)$. On $\{R_i\ge r\}$ at least $m$ positions after $j$ ring before position $i$. Given
$T_i=t$, the probability of this is at most $t^m$ times the $m$th elementary symmetric function of
$q^{j+1},q^{j+2},\dots$, which is $q^{mj}q^{m(m+1)/2}\prod_{\ell=1}^m(1-q^\ell)^{-1}$; as
$\E T_i^m=m!\,q^{-im}$,
\[
\Pr(R_i\ge r)\le m!\,q^{m(m+1)/2}q^{(j-i)m}\,P_q,\qquad P_q=\prod_{\ell\ge1}(1-q^\ell)^{-1}.
\]
For the lower bound scale the clock at $j$ to rate one. Then $R_j=r$ if $T_j=t\ge1$, every position
before $j$ rings before $t$ (probability at least $\pi_q=\prod_{\ell\ge1}(1-e^{-q^{-\ell}})>0$), the
$m$ positions $j+1,\dots,r$ ring before $t$ (probability at least $\prod_{\ell=1}^m tq^\ell/(1+tq^\ell)$,
by $1-e^{-x}\ge x/(1+x)$), and the positions after $r$ ring after $t$ (probability at least
$e^{-tq^{m+1}/c}$). Fix $\eps>0$ with $q(1+2\eps)<1$. Then $\prod_{\ell\ge1}(1+tq^\ell)\le C_\eps e^{\eps
t}$, and $q^{m+1}/c\le\eps$ for large $m$, so
\[
\Pr(R_j=r)\ge\frac{\pi_q}{C_\eps}q^{m(m+1)/2}\int_1^\infty t^me^{-(1+2\eps)t}\dd t
\ge\frac{\pi_q}{2C_\eps}q^{m(m+1)/2}\frac{m!}{(1+2\eps)^{m+1}}
\]
for large $m$, as the integral over $[0,1]$ is at most $1/(m+1)$. The ratio of the two bounds is at most
$C(q(1+2\eps))^m\to0$, uniformly in $i,j,r,n$.

\emph{Localization.} Let $A_n(h)=h+nKq^h$ and $s_n=\min_{h\in\mathbb Z_{\ge0}}A_n(h)$. The differences
$A_n(h+1)-A_n(h)=1-nKcq^h$ increase, so the minimum is at $h^*=\lceil t_n\rceil$, where
$nq^{h^*}\le1/(Kc)$. By \eqref{eq:slow}, the cyclic shift by $h^*$ costs at most
$h^*+(n-h^*)Kq^{h^*}+Cnq^{2h^*}$, so $L_n\le s_n+C/n$. For the lower bound let
$b=\lceil\sqrt{\log n}\,\rceil$, so that $ncq^b/\log n\to\infty$. By \eqref{eq:slow} and $K-K_i\le q^i/c$
there are $a_n=K-O(q^b)$ with $F_{i,i+h}\ge a_nq^h$ for $i,h\ge b$; put $s=\min_{h\in\mathbb Z_{\ge0}}(h+na_nq^h)$, so
that $s=s_n-O(q^b)$ and $s=O(\log n)$. Exactly as in the proof of Proposition~\ref{prop:exc-opt}, with
$s$ in place of $S_n$, $F_{i,i+h}\ge(s-h)/(n+s)-\delta_i$ for all valid $i,h$, where $\delta_i=s/(n+s)$
for $i<b$ and $\delta_i=0$ otherwise: for $i,h\ge b$ because $na_nq^h\ge s-h$; for $0\le h<b$
because $F_{i,i+h}\ge cq^b\ge s/n$; for $i<b$ trivially; and for $h<0$ as there. Write
$e_i=F_{i,p(i)}-(s-h_i)/(n+s)$ with $h_i=p(i)-i$. Since $\sum_ih_i=0$, an optimal $p$ has
$\sum_ie_i=L_n-ns/(n+s)\le s_n-s+s^2/n+C/n\to0$, and as $\sum_i\delta_i=O((\log n)^{3/2}/n)$,
\[
\eps_n:=\sup_p\sum_i\max(e_i,0)\longrightarrow0,
\]
the supremum over optimal arrangements. A label with $0\le h_i\le H$ has $e_i\ge cq^H-s/(n+s)$; one with
$h_i\ge\eta n$ has $e_i\ge(\eta n-s)/(n+s)$; a wrapped label, $h_i=-r<0$, has $e_i\ge c-(s+r)/(n+s)$, and
if $R\le r\le(1-\eta)n$ also $e_i\ge\eta-q^R/c-s/(n+s)$. Taking $q^R/c\le\eta/2$, we find $g_n\to\infty$ and
$\eta_n\to0$ such that, for large $n$, in every optimal arrangement each displacement $h_i$ lies in
$[g_n,\eta_nn]$ or is at most $-(1-\eta_n)n$. In particular a wrapped label $i$ has $i\ge(1-\eta_n)n$ and
$p(i)\le\eta_nn$.

\emph{Exchanges.} Let $p$ be optimal and $n$ large. For labels $i,i+1$ with positions $j=p(i)$ and
$l=p(i+1)$, exchanging the two positions changes the cost by $\Pr(R_j=i+1)-\Pr(R_l=i+1)$, which is
therefore nonnegative. (a) If $i$ is wrapped and $i+1$ is not, then
$\Pr(R_j=i+1)\le1-F_{i,j}\le q^{i-j}/c\le q^{(1-\eta_n)n}/c$, while $l-(i+1)\in[g_n,\eta_nn]$ and
\eqref{eq:slowdiff} give $\Pr(R_l=i+1)\ge\frac{c^2}2q^{\eta_nn}$, which is larger: a contradiction. So
the wrapped labels are the last ones, $n-w+1,\dots,n$. (b) If $i,i+1\le n-w$ and $j>l$, then
\eqref{eq:slowdiff} in row $i+1$ gives $\Pr(R_l=i+1)>\Pr(R_j=i+1)$: so $p$ increases on $[1,n-w]$.
(c) If $i,i+1>n-w$ and $j<l$, the bound on late ranks with positions $j<l$ and rank $i+1$, where
$i+1-l\ge(1-2\eta_n)n$, gives $\Pr(R_j=i+1)<\Pr(R_l=i+1)$: so $p$ decreases on $[n-w+1,n]$. (d) If a
label $i\le n-w$ has a position $j$ below the position $l$ of a wrapped label $r$, exchanging them
changes the cost by $(F_{i,l}-F_{i,j})+(F_{r,j}-F_{r,l})\le-\frac{c^3}2q^{j-i}+q^{r-l}/c<0$, by
\eqref{eq:slowdiff} and $1-F_{r,l}\le q^{r-l}/c$, since $j-i\le\eta_nn$ and $r-l\ge(1-\eta_n)n$. So the
wrapped labels hold the positions $1,\dots,w$, and $p=E_w$. This proves (i).

\emph{The cost of $E_h$.} Let $C_n(h)$ be the cost of $E_h$. Its wrapped labels have backward displacement magnitudes at least $n-2h+1$, so by \eqref{eq:slow} and $\sum_i(K-K_i)\le q/c^2$,
\[
C_n(h)=h+(n-h)Kq^h+O\bigl(q^h+nq^{2h}+hq^{n-2h}\bigr)\qquad(1\le h\le n/2).
\]
For an optimal $E_w$, the bound $F_{i,i+w}\ge cq^w$ gives $L_n\ge w-o(1)+\frac c2nq^w$; with
$L_n\le s_n+C/n\le A_n(\lceil(\log n)/d\rceil)+C/n\le(\log n)/d+1+K+C/n$ and $z=w-(\log n)/d$ this gives
$z+\frac c2e^{-dz}\le C$, so $|z|\le C$. Hence $nq^w=O(1)$, and the error terms above, together with
$wKq^w$, are $O((\log n)/n)$ at $h=w$ and at $h=h^*$. Therefore $s_n-C(\log n)/n\le A_n(w)-C(\log
n)/n\le L_n\le C_n(h^*)\le s_n+C(\log n)/n$. Finally $nKq^{t_n}=1/c$ gives
$s_n=A_n(t_n+v_n)=t_n+v_n+q^{v_n}/c$, which is (ii). Since $\varphi''>0$ and $\varphi(1)=1+q/c=1/c$,
$\varphi$ is nonconstant; since $t_n\to\infty$ and $t_{n+1}-t_n\to0$, the $v_n$ are dense in $[0,1]$.
\end{proof}

\begin{remark}
In Proposition~\ref{prop:exc-arr}(ii) the empirical law of $(i/n,a(i))$ converges to that of the fast labels
first, yet the excedance fraction tends to $1$ rather than $f(d)$. At the scale
$\beta\sim n$ the excedance fraction is not a function of the macroscopic
arrangement, so optimization at this scale must distinguish arrangements with
the same macroscopic limit. The grid matters in Propositions~\ref{prop:exc-arr}
and~\ref{prop:exc-opt}: constant values give the uniform permutation at every
temperature, whose expected excedance fraction is $(n-1)/(2n)$.
\end{remark}

The constant $K$ of Theorem~\ref{prop:exc-eventual} has a closed form.

\begin{proposition}[The constant of the optimal cost]\label{prop:K}
Let $d>0$, $q=e^{-d}$, $c=1-q$, and let $K$ and the clocks $Z_k$ be as in
Theorem~\ref{prop:exc-eventual}. Let $R=1+\#\{j\ge1:Z_j<Z_0\}$ be the rank of $Z_0$ among the clocks
$Z_j$, $j\ge0$, and let $B_1,B_2,\dots$ be independent with $\Pr(B_j=1)=c=1-\Pr(B_j=0)$. Then
\[
K=\E q^{R-1}=\int_0^\infty e^{-t}\prod_{j\ge1}\bigl(q+ce^{-tq^j}\bigr)\dd t
=\E\Bigl[\frac1{1+\sum_{j\ge1}B_jq^j}\Bigr].
\]
Consequently $1/(1+q)<K<1$, $K=\log2$ when $q=1/2$, and $K\to e^{-\gamma}$ as $d\to0$.
\end{proposition}

\begin{proof}
\emph{The rank form.} Since $\sum_{j\ge0}\Pr(Z_j\le t)\le t/c$, only finitely many of the clocks
$Z_j$, $j\ge0$, ring before any fixed time. So their order statistics $T_1<T_2<\cdots$ are defined
and $R$ is finite; put $T_0=0$. For $i\ge1$ the clocks $Z_k$, $k\ge1-i$, have the joint law of
$q^{i-1}Z_{k+i-1}$, so the constant $K_i$ of the proof of Theorem~\ref{prop:exc-eventual} is
$q^{i-1}\E T_i$. Let $N'(t)=\#\{j\ge1:Z_j\le t\}$. Fewer than $i$ clocks have rung by time $t$
exactly when $N'(t)\le i-2$, or $N'(t)=i-1$ and $Z_0>t$. As $Z_0$ is independent of $N'$,
\[
\Pr(T_i>t)=\Pr\bigl(N'(t)\le i-2\bigr)+e^{-t}\Pr\bigl(N'(t)=i-1\bigr).
\]
The clocks $Z_j$, $j\ge1$, have the joint law of $q^{-1}Z_{j-1}$, so the $(i-1)$th smallest of them
has the law of $q^{-1}T_{i-1}$, and the first term integrates over $t$ to $q^{-1}\E T_{i-1}$. The
second integrates to $\Pr(N'(Z_0)=i-1)=\Pr(R=i)$. Hence $\E T_i=q^{-1}\E T_{i-1}+\Pr(R=i)$, that is
$K_i=K_{i-1}+q^{i-1}\Pr(R=i)$ with $K_0=0$, and
\[
K_i=\sum_{r=1}^iq^{r-1}\Pr(R=r)\longrightarrow\E q^{R-1}.
\]
As $K_i$ increases to $K$, $K=\E q^{R-1}$.

\emph{The integral and the Bernoulli form.} Given $Z_0=t$, $N'(t)$ is a sum of independent indicators
with $\Pr(Z_j\le t)=1-e^{-tq^j}$, so
$\E[q^{R-1}\mid Z_0=t]=\prod_{j\ge1}\bigl(1-c(1-e^{-tq^j})\bigr)=\prod_{j\ge1}(q+ce^{-tq^j})$;
integrating against the density $e^{-t}$ of $Z_0$ gives the integral. Each factor equals
$\E e^{-tB_jq^j}$, so by independence and dominated convergence the product is $\E e^{-tS}$ with
$S=\sum_{j\ge1}B_jq^j\le q/c$, and by Tonelli's theorem
$\int_0^\infty e^{-t}\E e^{-tS}\dd t=\E[1/(1+S)]$.

\emph{Consequences.} $\E S=\sum_{j\ge1}cq^j=q$ and $S$ is not almost surely constant, so Jensen's
inequality for the strictly convex function $x\mapsto1/(1+x)$ gives $K>1/(1+q)$, and $K<1$ because
$\Pr(S>0)>0$. At $q=1/2$ the $B_j$ are fair binary digits, so $S$ is uniform on $[0,1]$ and
$K=\int_0^1\dd x/(1+x)=\log2$. For the limit $d\to0$ fix $t>0$. Given $Z_0=t$,
$\Pr(Z_j\le t)=1-\exp(-e^{\log t-dj})=p_j(\log t)$, so $R-1$ has the law of $A_\infty(\log t)$ of
Theorem~\ref{thm:exc}. By the proof of Proposition~\ref{prop:exc-zero}, $dA_\infty(g)\to\E(g-G)^+$ in
$L^2$ as $d\to0$, and, substituting $s=te^{-u}$,
\[
\E(\log t-G)^+=\int_0^\infty\bigl(1-\exp(-te^{-u})\bigr)\dd u=\int_0^t\frac{1-e^{-s}}s\dd s=\mathrm{Ein}(t).
\]
So, given $Z_0=t$, $q^{R-1}=e^{-d(R-1)}$ converges in probability to $H(t)=e^{-\mathrm{Ein}(t)}$. It
lies in $[0,1]$, so $\E[q^{R-1}\mid Z_0=t]\to H(t)$, and dominated convergence gives
$K\to\int_0^\infty e^{-t}H(t)\dd t$. Since $\mathrm{Ein}'(t)=(1-e^{-t})/t$, the derivative of $tH(t)$
is $e^{-t}H(t)$. Moreover $tH(t)\to0$ as $t\to0$, and $tH(t)=\exp(\log t-\mathrm{Ein}(t))\to e^{-\gamma}$
as $t\to\infty$, because $\mathrm{Ein}(t)=\log t+\gamma+o(1)$ (Remark~\ref{rem:fixed-beta}). Hence the
integral is $e^{-\gamma}$.
\end{proof}

So the small-$d$ limit of Proposition~\ref{prop:exc-zero} is $f(0+)=\exp(-e^{-\gamma})=\exp(-\lim_{d\to0}K)$.
In both limits the constant enters through $\E G=-\gamma$: $\mathrm{Ein}(t)-\log t=\E(\log t-G)^+-\log t$
tends to $-\E G$ as $t\to\infty$.

The minimizer $\lceil t_n\rceil$ of the leading approximation $h+nKq^h$ in
Theorem~\ref{prop:exc-eventual}(ii) need not be the optimal shift: a correction of order $(\log n)/n$ to the threshold decides it outside the windows below.

\begin{proposition}[The optimal shift]\label{prop:shift}
Let $\beta=dn$ with $d>0$ fixed, let $q$, $c$, $K$, $t_n$, $L_n$ and $E_h$ be as in
Theorem~\ref{prop:exc-eventual}, and put $u_n=t_n-t_n/(dn)$. There is a constant $C_d$ such that the
following hold for all $n$ large enough, depending on $d$.
\begin{enumerate}[label=(\roman*)]
\item Every arrangement attaining $L_n$ is $E_w$ for an integer $w$ with
$u_n-C_d/n\le w\le u_n+1+C_d/n$. In particular, if the distance from $u_n$ to the nearest integer
exceeds $C_d/n$, then $E_{\lceil u_n\rceil}$ is the only optimal arrangement; otherwise only $E_m$ and
$E_{m+1}$ can be optimal, where $m$ is the integer nearest to $u_n$.
\item For every large integer $m$, the size $n=\lfloor e^{dm}/(Kc)\rfloor+1$ has $\lceil t_n\rceil=m+1$,
while $E_m$ is its only optimal arrangement.
\end{enumerate}
\end{proposition}

\begin{proof}
Constants $C$ depend on $d$ only, and $n$ is large. By Theorem~\ref{prop:exc-eventual}(i) every
optimal arrangement is some $E_w$, and the last step of its proof gives $|w-(\log n)/d|\le C$, so
$|w-t_n|\le C_1$. Let $H_n$ be the set of integers $h$ with $|h-t_n|\le C_1+1$; as $t_n\to\infty$,
$H_n\subset[1,n/2]$. For $h\in H_n$, $q^h\le C/n$, so the error term in the expansion of the cost $C_n(h)$ of $E_h$ in that proof is
$O(1/n)$:
\[
C_n(h)=h+(n-h)Kq^h+O(1/n)\qquad(h\in H_n).
\]
Hence, for $h,h+1\in H_n$, using $nKcq^{t_n}=1$ and $Kq^{h+1}=O(1/n)$,
\[
C_n(h+1)-C_n(h)=1-Kq^h\bigl(c(n-h)+q\bigr)+O(1/n)=1-q^{h-t_n}\Bigl(1-\frac hn\Bigr)+O(1/n).
\]
Now $q^{t_n-u_n}=e^{-t_n/n}=1-h/n+O(1/n)$, because $|h-t_n|\le C$ and $t_n=O(\log n)$; as
$q^{h-t_n}\le q^{-C_1-1}$, this gives $q^{h-t_n}(1-h/n)=q^{h-u_n}+O(1/n)$. Therefore
\[
\Delta_n(h):=C_n(h+1)-C_n(h)=1-q^{h-u_n}+\rho_n(h),\qquad|\rho_n(h)|\le C_2/n .
\]
Since $u_n=t_n+O((\log n)/n)$, every $h\in H_n$ has $|h-u_n|\le C_1+2$, and for $|x|\le C_1+2$ the
number $1-q^x$ has the sign of $x$ and $|1-q^x|\ge\kappa|x|$ with $\kappa=de^{-d(C_1+2)}$. Put
$C_d=C_2/\kappa$. Then $\Delta_n(h)>0$ if $h>u_n+C_d/n$, and $\Delta_n(h)<0$ if $h<u_n-C_d/n$.

(i) Let $E_w$ be optimal. Then the integers $w-1,w,w+1$ lie in $H_n$, and
$C_n(w)\le C_n(w\pm1)$. So $\Delta_n(w)\ge0$, which forces $w\ge u_n-C_d/n$, and $\Delta_n(w-1)\le0$,
which forces $w-1\le u_n+C_d/n$. If $u_n$ is farther than $C_d/n$ from every integer, the only
integer in $[u_n-C_d/n,u_n+1+C_d/n]$ is $\lceil u_n\rceil$, and since an optimal arrangement exists
it is $E_{\lceil u_n\rceil}$. Otherwise $|u_n-m|\le C_d/n$, and once $2C_d/n<1$ the interval contains
only $m$ and $m+1$.

(ii) With $n=\lfloor e^{dm}/(Kc)\rfloor+1$ we have $e^{dm}<nKc\le e^{dm}+Kc$. Hence $t_n>m$ and, as
$e^{dm}\ge(n-1)Kc$, $t_n-m\le\log(1+Kce^{-dm})/d\le1/(d(n-1))$; so $\lceil t_n\rceil=m+1$. Also
$m-u_n=t_n/(dn)-(t_n-m)\ge\bigl(t_n-n/(n-1)\bigr)/(dn)$, which exceeds $C_d/n$ for large $m$ because
$t_n\to\infty$, and $m-u_n\le t_n/(dn)\le1/2$. So $u_n$ is farther than $C_d/n$ from every integer,
$\lceil u_n\rceil=m$, and by (i) $E_m$ is the only optimal arrangement.
\end{proof}

The two candidate costs in (ii) differ by $O((\log n)/n)$, so the value of $L_n$ in
Theorem~\ref{prop:exc-eventual}(ii) is unaffected.

\section{A Mallows analogue}\label{sec:mallows}

With $a(i)=i/n$ the Luce weights are geometric, $\theta_i=q^{-i}$ with
$q=e^{-\beta/n}$. We compare this law with the Mallows law proportional to $q^{\operatorname{inv}(\sigma)}$, using the same parameter $q$ (Section~\ref{sec:intro}).
The Mallows law has a total-variation profile of the same Gaussian form, at
the scale $n^{3/2}(1-q)\asymp1$, that is $\beta\asymp n^{-1/2}$. The result
is independent of the Luce results: its proof uses the independence of the
Lehmer digits in place of the martingale of Section~\ref{sec:tv}.

\begin{proposition}[Mallows]\label{prop:mallows-tv}
If $n^{3/2}(1-q)\to\lambda\in[0,\infty)$, then
$\TV(\mathrm{Mallows}(n,q),U)\to2\Phi(\lambda/12)-1$. If $0<q<1$ and $n^{3/2}(1-q)\to\infty$, the distance tends to one.
\end{proposition}

\begin{proof}
Write $\delta=-\log q$, so $n^{3/2}\delta\to\lambda$. Under $U$ the Lehmer
digits $D_1,\dots,D_n$ of $\sigma$ are independent, $D_i$ uniform on
$\{0,\dots,i-1\}$, and the inversion number is $\sum_iD_i$. Since the Mallows
normalising constant is $\prod_i(1+q+\dots+q^{i-1})=n!\prod_i\E_Uq^{D_i}$, the
log-likelihood ratio of Mallows against $U$ is
\[
\Lambda=\sum_{i=1}^n\xi_i,\qquad \xi_i=-\delta D_i-\log\E_Ue^{-\delta D_i},
\]
a sum of independent terms. Each satisfies $|\xi_i-\E\xi_i|\le2\delta n\to0$,
and $\sum_i\Var\xi_i=\delta^2\sum_i(i^2-1)/12\to s^2=\lambda^2/36$. The
cumulant expansion of $\log\E e^{-\delta D_i}$ has vanishing third term, since
$D_i$ is symmetric about its mean, so
$\E\xi_i=-\delta^2\Var D_i/2+O(\delta^4i^4)$ and
$\E\Lambda=-s^2/2+o(1)+O(\delta^4n^5)\to-s^2/2$. By the Lindeberg central limit
theorem, whose condition holds trivially for uniformly vanishing increments,
$\Lambda\Rightarrow Z\sim N(-s^2/2,s^2)$ under $U$ (for $\lambda=0$, $Z=0$).
Finally $\TV(\mathrm{Mallows}(n,q),U)=\E_U(1-e^\Lambda)^+$, and $x\mapsto(1-e^x)^+$
is bounded and continuous, so the distance tends to
\[
\E(1-e^Z)^+=\Pr(Z<0)-\E\bigl[e^Z;Z<0\bigr]=\Phi(s/2)-\Phi(-s/2)=2\Phi(\lambda/12)-1,
\]
because under the tilt by $e^Z$ the law of $Z$ is $N(s^2/2,s^2)$.
Now let $n^{3/2}(1-q)\to\infty$; then $\delta\ge1-q$ and $n^{3/2}\delta\to\infty$.
Under Mallows the digits are again independent, with $\Pr(D_i=k)\propto e^{-\delta k}$
on $\{0,\dots,i-1\}$; write $\Var_s$ and $\E_s$ for this law with $\delta$
replaced by $s$. Each $\Var_s D_i\le(i-1)^2/4$, so $\Var_\delta I\le n^3$ and
$\Var_UI\le n^3$ for the inversion number $I=\sum_iD_i$. If $si\le1$, the
probabilities of the tilted law lie within a factor $e$ of $1/i$, so
$\Var_sD_i=\min_c\E_s(D_i-c)^2\ge e^{-1}(i^2-1)/12$. Since
$\frac{\dd}{\dd s}\E_sD_i=-\Var_sD_i$,
\[
\Delta=\E_UI-\E_\delta I=\sum_i\int_0^\delta\Var_sD_i\dd s
\ge c\sum_{i=2}^n i^2\min(\delta,1/i),
\]
which is at least $c\delta n^3$ if $\delta\le1/n$ and at least $cn^2$
otherwise; in both cases $\Delta/n^{3/2}\to\infty$. The event
$\{I<\E_UI-\Delta/2\}$ has $U$-probability at most $4n^3/\Delta^2$ and
Mallows probability at least $1-4n^3/\Delta^2$, by Chebyshev's inequality, so
the distance tends to one.
\end{proof}

\begin{remark}
We have not found this profile stated in the literature. The published bounds we know are coupling bounds of the form $1-q^{k^2}$
(Gladkich and Peled~\cite[Claim~4.12]{GP}) and universality of pattern counts when
$n^{3/2}(1-q)\to0$ (Dubach~\cite[Corollary~2.2]{Dubach}). A numerical check, with exact
Mallows probabilities evaluated over $20\,000$ uniform Lehmer codes, gives
$0.133$, $0.501$, $0.817$, $0.987$ at $\lambda=2,8,16,30$ for $n=200$, and
$0.132$, $0.496$, $0.821$, $0.989$ for $n=2000$, against the predicted
$0.132$, $0.495$, $0.818$, $0.988$.
\end{remark}

\section{Numerical checks}\label{sec:numerics}

The checks below enter no proof.

\emph{Total variation (Theorem~\ref{thm:tv}).} With $a(i)=i/n$ we estimated $\TV=\E_U[(1-n!P_\beta(\pi))^+]$ from exact
Plackett--Luce probabilities over $4000$ uniform permutations ($1500$ at
$n=4000$); standard errors are $0.001$--$0.009$. Writing $x=\beta\sqrt n$:
\begin{center}
\begin{tabular}{lccccccc}
\toprule
$x$ & 0.5 & 1 & 2 & 4 & 8 & 16 & 32\\
\midrule
prediction & 0.058 & 0.115 & 0.227 & 0.436 & 0.752 & 0.979 & 1.000\\
$n=100$ & 0.057 & 0.112 & 0.229 & 0.435 & 0.747 & 0.976 & 1.000\\
$n=1000$ & 0.055 & 0.111 & 0.225 & 0.433 & 0.748 & 0.974 & 1.000\\
$n=4000$ & 0.059 & 0.115 & 0.226 & 0.424 & 0.767 & 0.980 & 1.000\\
\bottomrule
\end{tabular}
\end{center}

\emph{Excedances (Theorem~\ref{thm:exc}).} Numerical integration gives $f(0.1)=0.551387$, $f(0.3)=0.510799$,
$f(1)=0.330892$ and $f(3)=0.049670$, to six places; simulation at $n=8000$ gives $0.552$, $0.511$,
$0.331$ and $0.049$. At $d=0.01$ simulation gives $0.567$ at $n=8000$. The
closed form of the fixed-$\beta$ limit $\mathcal E_\infty(\beta)$ gives $0.5703$ at $\beta=1000$ and
$0.5704$ at $\beta=30\,000$.

\emph{Fixed points with the fast labels last (Proposition~\ref{prop:fix}).} The bias $\Pr(D\text{ even})-\frac12$ is $4.9\times10^{-2}$ at $d=1$,
$1.5\times10^{-3}$ at $d=1/2$ and $1.4\times10^{-5}$ at $d=0.3$, so the
parity bias disappears quickly as $d\to0$; at $d=3$, $\Pr(D\text{ even})=0.905$,
close to the single fixed point of the frozen reversal at odd $n$. Simulation
of $20\,000$ permutations at $n=2001$ and $n=2000$ gives mean fixed-point
counts $0.546$ and $0.457$ at $d=1$ (limits $0.549$ and $0.451$), and $0.904$
and $0.096$ at $d=3$ (limits $0.905$ and $0.095$).

\emph{Fluctuations (Theorems~\ref{thm:exc-clt} and~\ref{thm:exc-last}).}
Two-dimensional numerical integration of the covariance series gives
$\sigma_d^2=0.138480$, $0.175048$, $0.111644$ and $0.046979$ at $d=0.5,1,2,3$;
simulated stationary covariances give $0.13847$, $0.17506$ and $0.11166$ at
$d=0.5,1,2$, with standard errors at most $6\times10^{-5}$. With the fast
labels last, the limit $\E B_0=-\frac12\Pr(D\text{ odd})$ is $-0.249261$,
$-0.225729$, $-0.116724$ and $-0.047302$ at the same $d$, and numerical
integration of the exact mean $\E(N_n-m)$ at $n=80$ and $81$ agrees with
$\mp\frac12\Pr(D\text{ odd})$ to $2\times10^{-9}$.

\emph{Optimal arrangements (Proposition~\ref{prop:exc-opt}, Theorem~\ref{prop:exc-eventual} and Proposition~\ref{prop:shift}).} A cyclic shift
has the right leading term but need not be optimal. We computed the matrix
$F_{ij}$ of the proof exactly, in rational arithmetic, at $q=1/2$. For $n=6$ the
unique arrangement minimising $\E(n-N_n)$ is $p=(3,4,5,6,2,1)$, with value
$2.645991$; the best cyclic shift, $p=(3,4,5,6,1,2)$, gives $2.649682$, worse by
$0.003691$. For $n=7$ and $8$ the unique minimiser is again
$(3,\dots,n,2,1)$, ahead of the shift $(3,\dots,n,1,2)$ by
$4.19\times10^{-4}$ and $2.87\times10^{-5}$. At $n=12$ an exact assignment
computation gives the minimiser $(3,\dots,12,2,1)$, ahead of the best shift by
only $2.68\times10^{-12}$. We used exact arithmetic to certify this ordering.
These minimisers are the arrangement $E_2$ of Theorem~\ref{prop:exc-eventual}. It differs from
the shift by $2$ only on the last two labels, and the difference of the two costs is
$\Pr(R_2=n)-\Pr(R_1=n)$, which explains its size. The same exact computation (rank laws by the
subset recursion over finished positions, the assignment with an exact dual certificate, and every
optimal assignment listed) gives a unique optimum of the form $E_h$ for $q=1/2$, $2\le n\le17$, and
for $q=1/3$, $2\le n\le16$, for $q=2/3,3/4$, $2\le n\le15$, and for $q=4/5$, $2\le n\le14$. For small $d$ the form sets in later: at $q=9/10$ the unique
optimum is $E_h$ for $n\le4$, $9\le n\le12$ and $n=15,16$, but not for $5\le n\le8$ or $n=13,14$, near
the values of $n$ where the optimal $h$ increases; for instance it is $(2,4,5,6,7,8,3,1)$ at $n=8$ and
$(3,4,6,7,\dots,13,5,2,1)$ at $n=13$. In binary64 quadrature we counted a match when the least computed cost among the $E_h$ was less than
$10^{-10}$ above the computed assignment minimum. This test cannot resolve the order of wrapped
positions or certify exact optimality. At $q=9/10$ it matched throughout $20\le n\le160$ but failed
at $n=19$. At $q=4/5$ it matched throughout $2\le n\le90$, and at $q=19/20$ throughout
$46\le n\le120$ with a failure at $n=45$.

\emph{The constant $K$ (Proposition~\ref{prop:K}).} Quadrature of the definition of $K$ agrees with
the product integral of Proposition~\ref{prop:K} to $2\times10^{-13}$ at
$q=1/5,1/3,1/2,2/3,3/4,4/5,9/10$ (for instance $K=0.581944$ at $q=9/10$), and Monte Carlo estimates of
$\E q^{R-1}$ from simulated clocks agree within two standard errors. At $q=1/2$ the product integral
agrees with $\log2$ to $35$ digits. The partial sums $\sum_{r\le i}q^{r-1}\Pr(R=r)$ agree with the
means $K_i$ of the order statistics to $10^{-14}$ for $i\le6$ at $q=1/2$ and $4/5$. As $d\to0$,
$(K-e^{-\gamma})/d$ is $0.1944$ at $d=0.1$ and $0.19458$ at $d=0.005$.

\emph{The optimal shift (Proposition~\ref{prop:shift}).} In the exact computations above, at $q=1/2$
and $n=12,13$ the optimum $E_2$ is $E_{\lceil u_n\rceil}$, while $\lceil t_n\rceil=3$. For each sweep $n_0\le n\le N$ we compared in binary64 only the shifts $E_h$ with $\max(0,\lfloor t_{n_0}\rfloor-4)\le h\le\lceil t_N\rceil+4$, computing each cost as an integral over the clock of each position with
the positions farther than a fixed distance dropped (changing each cost by less than $10^{-13}$); for
$n\le14$ these costs agree with the exact ones to $6\times10^{-13}$. In these sweeps ``cheapest'' and ``fails'' refer only to this search window. The cheapest $E_h$ is
$E_{\lceil u_n\rceil}$ for every $n$ from $133$ to $10^6$ at $q=1/2$. At $q=1/3,2/3,3/4,4/5$, for $n$
starting respectively at $83,227,321,415$ and ending at $10^6$, it is $E_{\lceil u_n\rceil}$ except for $2$, $5$, $17$ and $37$ values of
$n$, at each of which $u_n$ lies within $5/n$ above an integer $m$ and $E_m$ is cheapest; at $q=9/10$
($859\le n\le2\times10^5$) the same holds for $181$ values of $n$, with $u_n$ within $35/n$ above
$m$. These bounds describe the sampled ranges. The rule $\lceil t_n\rceil$ fails for about $m$
consecutive values of $n$ just above $e^{dm}/(Kc)$, for each $m$ in range: at $q=1/2$, for instance,
for $739\le n\le746$, where $E_8$ is cheapest and $\lceil t_n\rceil=9$.

\section{Open problems}\label{sec:open}

At $\beta=dn$ the fluctuations of the excedance count are described for both
monotone arrangements (Theorems~\ref{thm:exc-clt} and~\ref{thm:exc-last});
for other arrangements, and at fixed $\beta$, they are open. Over arrangements
of the grid the largest limiting excedance fraction at this scale is one, and
the least expected number of labels that are not excedances is
$(\log n)/d+O(1)$ (Propositions~\ref{prop:exc-arr} and~\ref{prop:exc-opt}).
For large $n$ the optimizers are cyclic shifts with the wrapped positions
reversed, the bounded correction is asymptotically periodic in $\log n$
(Theorem~\ref{prop:exc-eventual}), its constant $K$ has a closed form
(Proposition~\ref{prop:K}), and the optimal shift is $\lceil u_n\rceil$ away from windows of width
$O(1/n)$ around the integers (Proposition~\ref{prop:shift}). How large $n$ must be is open: the
proof gives no explicit bound, and for small $d$ the exact optima at moderate
$n$ are not of this form (Section~\ref{sec:numerics}). Numerically $K$ decreases as $q$ increases,
and $(K-e^{-\gamma})/d$ converges as $d\to0$; we have proofs of neither. The optimization at
fixed $\beta$ is also open.
More broadly, the scales $n^{-1/2}$, $1$,
$\sqrt n$, $n$ and $n\log n$ of the same path suggest asking which further
statistics change at each scale and whether their limits have explicit
profiles.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model
audits, each system checking work produced by the other. The author designed and directed the research
program. \par The total-variation and excedance results were first written as two sections of the
companion paper~\cite{Cycles}; they are separated here because they share no argument with the cycle
results. Theorems~\ref{thm:tv} and~\ref{thm:exc} and Propositions~\ref{prop:exc-zero} and~\ref{prop:mallows-tv} are stated
in Lean~4, in the folder \texttt{luce/} of the library \texttt{positive-geometry-lean}, version 0.6.3 (Zenodo, \url{https://doi.org/10.5281/zenodo.25242583}); none is proved there. The other numbered results are not stated in Lean. The
numerical checks enter no proof. \par
The decision to circulate this document is the author's; the mathematics itself awaits external
verification. Accordingly, the results are offered as \emph{proof candidates pending external review},
and no claim in this document should be treated as established until that review has occurred.

\end{document}